\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\title{Fourier spectra of Gaussian multiplicative chaos at isolated finite-type points}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the Fourier spectra of volume and surface Gaussian multiplicative chaos for smooth boundaries with nonzero Gaussian curvature apart from isolated finite-type points. The volume formula specializes to the finite-type Fourier-dimension formula conjectured by Orsoni and Verreault. The argument combines a local square-mass estimate, a two-scale oscillatory decomposition and localized anisotropic Fourier tests.
\end{abstract}

\paragraph{Statement.}
Write $d=n+1\ge2$. Let $D$ be a nonempty bounded domain with smooth compact boundary $S$, and let the real Gaussian field be defined on a neighborhood of $\overline D$. Assume its covariance is smooth off the diagonal and equals $\log(1/|x-y|)$ plus a smooth function near the diagonal. Let $\mu$ be the restriction of volume chaos to $D$, and let $\nu$ be the separate chaos with reference measure $\sigma_S$. Use $0<\gamma^2<2d$ for $\mu$ and $0<\gamma^2<2n$ for $\nu$, with $\gamma>0$.
For $2\le q\le\infty$, denote by $F_q$ the Fourier spectrum with parameter $2/q$. Equivalently $F_q$ is the supremum of the exponents $s$ for which $\|\widehat\omega\|_{L^q(A_R,R^{-d}\dd\xi)}\lesssim R^{-s/2}$, where $A_R=\{\xi:R\le|\xi|<2R\}$ and $R$ runs through dyadic values. Set
\[
 D_k=\begin{cases}
 k-\gamma^2,&\gamma^2\le k/2,\\
 (\sqrt{2k}-\gamma)^2,&k/2<\gamma^2<2k,\\
 0,&\gamma^2\ge2k.
 \end{cases}
\]
When $\gamma^2<2n$ put $\beta=n+\gamma^2/2$, $p_*=\sqrt{2n}/\gamma$, and
\[
 L(q)=\begin{cases}
 \beta-\gamma^2q/2,&q\le p_*,\\
 \beta-\gamma\sqrt{2n}+n/q,&q\ge p_*,
 \end{cases}
 \qquad T_m(q)=\frac2m\left(\beta+\frac{(m-1)n}{q}\right).
\]
\begin{theorem}
Suppose the Gaussian curvature of $S$ is nonzero except at finitely many points. At each exceptional point, in orthonormal tangent coordinates, the graph starts with a homogeneous polynomial $P_m$ of degree $m>2$ and $\det\nabla^2P_m(y)\ne0$ for $y\ne0$. Set $B(q)=\min\{L(q),\min_m T_m(q)\}$, omitting the inner minimum if there are no exceptional points. Almost surely, simultaneously for $q\in[2,\infty]$,
\[
 F_q(\nu)=\min\{D_n,B(q)\},\qquad F_q(\mu)=\min\{D_d,2+B(q)\}.
\]
When $2n\le\gamma^2<2d$, the volume formula reads $F_q(\mu)=D_d$.
\end{theorem}
Neither global convexity nor connectedness of $S$ is assumed.
For even $m\ge4$ the boundary of $D_m=\{(y,z):|y|^m+z^2<1\}$ is regularly curved away from the poles: its defining function has positive definite Hessian there. The pole graphs start with $\mp|y|^m/2$. The theorem yields
\[
 F_\infty(\mu)=\min\{D_d,\ 2+(\sqrt n-\gamma/\sqrt2)^2,\ 2+(2n+\gamma^2)/m\},
\]
the formula in \cite[Section 1.5]{OV}. The strictly convex Fourier-dimension endpoint was already obtained in \cite{OV}.
The volume result with $D_d\le2$ follows from \cite[Theorem 1.2 and (2.4)]{OV} and spectral monotonicity. This also disposes of $\gamma^2\ge 2n$ for volume. Below $\gamma^2<2n$.

\paragraph{Change of model.}
Multiplication of a compactly supported finite measure by a smooth positive function near its support preserves $F_q$. Extend the multiplier smoothly with compact support. In Fourier space convolve with its Schwartz transform. In the translation range $|\eta|\le R/2$, Minkowski on a fixed enlargement of $A_R$, covered by finitely many dyadic annuli, preserves the annular bound. In the remainder use boundedness of the measure's Fourier transform to get $O(R^{-N})$ for every $N$. Apply this also to a smooth compactly supported extension of the reciprocal near the support. The smooth Gaussian completion in \cite[Proposition 2.3]{OV} therefore transfers the entire spectrum: the original and auxiliary covariances are completed to the same covariance by adding independent smooth Gaussian fields, multiplying each chaos by a smooth positive density on the common compact neighborhood. This applies also to surface reference measure.

Use the finite-range model of \cite[Section 2.4]{OV}, with independent scales and smooth positive definite radial kernel $k$ supported on the unit ball, $k(0)=1$. Write $X_s$ for the field from scales $[s,1]$, $\rho_s=\exp(\gamma X_s-\gamma^2\log(1/s)/2)$ and $\Delta_s=\rho_{s/2}-\rho_s$. Given the past at $s$, $\Delta_s$ and its derivatives are centered and independent on sets separated by more than $s$. For each fixed derivative order, $s^j\partial^jX_s$, $j\ge1$, and the scaled derivatives of $X_{s/2}-X_s$ including order zero, are $O(\sqrt{1+\log(1/s)})$ almost surely on dyadic $s$ on the compact neighborhood. Their variances are bounded and their canonical metrics are bounded by $C|x-y|/s$, so the Gaussian entropy and concentration bounds give this after summing the exceptional probabilities. The Gaussian tail bound also gives $X_a=o(\log(1/a))$ at each fixed exceptional point; hence $\rho_a=a^{\gamma^2/2+o(1)}$ uniformly within distance $Ca$ of it.

\paragraph{Square masses and conditional sums.}
In a chart dilated by $a$ around an exceptional point write $s=at$. Ordinary charts have $a=1$. The rescaled maps are uniformly bi-Lipschitz with original Jacobian comparable to $a^n$. The field $Y_t=X_{at}-X_a$ in rescaled coordinates has covariance within a bounded amount of $\log_+(1/(|z-w|\vee t))$. Apart from the common factor $a^\beta$ and arbitrarily small power losses, representative cell masses are $m_t(z)=t^n\exp(\gamma Y_t(z)-\gamma^2\log(1/t)/2)$. For $t\le u\le1$ and a $u$-box $Q$ let $H_Q^2=\sum_{z\in Q^+}m_t(z)^2$ with $Q^+$ a fixed enlargement. For $p=\min(q,p_*)$ and $\zeta(p)=\beta p-\gamma^2p^2/2$,
\[
 \E H_Q^p\lesssim u^{\zeta(p)}(t/u)^{pD_n/2}. \tag{1}
\]
For $p\le2$, subadditivity gives $(u/t)^nt^{\zeta(p)}$, and $\zeta(p)-n=pD_n/2$ since $p=p_*$ or $p=2$. For $p>2$, $H_Q^2=t^{n-\gamma^2}$ times the mass of the $2\gamma$ variance-normalized chaos sampled at cell centers and extended constantly over cells. The covariance differs from the continuous cut-off covariance by a bounded amount, including for points in the same cell. Apply Kahane's comparison after adding an independent Gaussian constant and use \cite[Proposition 2.2]{OV} with moment $p/2<n/(2\gamma^2)$, which is strict since $p>2$ implies $\gamma^2<n/2$. The moment of that chaos mass is bounded by $C u^{(n+2\gamma^2)p/2-\gamma^2p^2/2}$, yielding (1). At $p_*=2$ use the first argument only.

There are $O(u^{-n})$ boxes. Markov, Borel--Cantelli over $a,t,u$, and the inequality $\|H\|_{\ell^q}\le\|H\|_{\ell^p}$ give for every $\epsilon>0$ almost surely
\[
 u^{n/q}\|H\|_{\ell^q}\lesssim_\epsilon (at)^{-\epsilon}
 u^{L(q)}(t/u)^{D_n/2}. \tag{2}
\]
The failure bounds are summable by $\sum_{a,t}(1+|\log t|)(at)^{\epsilon p}<\infty$ on dyadics, and $n/q+(\zeta(p)-n)/p=L(q)$. For ordinary volume cells the case $u=a=1$ is the same with $n$ replaced by $d$.

For a band integral with smooth bounded deterministic coefficient and normalized derivative $s^\ell\partial^\ell$, split cells into finitely many colors with separation greater than $s$ within each color. Given the past, each cell integral is centered and has any fixed $b$-moment norm, $b\ge2$, bounded by a constant times its past representative mass up to $s^{-\epsilon}$. This follows by differentiating $\Delta_s=\rho_s[\exp(\gamma(X_{s/2}-X_s)-\gamma^2\log2/2)-1]$. The band has uniformly bounded scaled Gaussian moments; the coarse derivatives can first be bounded by past-measurable suprema and then by the derivative estimates above. Conditional Marcinkiewicz--Zygmund on each color and Markov bound the integral by
\[
 a^\beta\Big(\sum_{\text{cells meeting the cutoff}}m_t(z)^2\Big)^{1/2} \tag{3}
\]
up to $R^{O(\epsilon)}s^{-O(\epsilon)}$. Use threshold $(R/s)^\epsilon$ and $b$ sufficiently large to sum failures over dyadic $R,s,a$ and frequency meshes of spacing $R^{-C}$ in angular and radial variables, with $C>10d+20$. There are polynomially many mesh points, and only logarithmically many chart cutoffs per fixed frequency and scale. The supremum may be taken over all dyadic spatial scales at issue, since the $s$-sum of the failure factors converges. Bounded support and finite mass make the full Fourier transform Lipschitz; the mesh therefore controls its normalized continuous annular norms up to a negligible mesh error. Caps of angular radius at least a constant times $R^{-1}$ have mesh weights bounded by a constant times their spherical areas. One can include mesh cells at annular endpoints using enlarged annuli.

Take dyadic $\delta\asymp R^{-1+\eta}$ for $0<\eta<1/2$. By (2) at $u=1$ and (3), bands below $\delta$ give uniform error at most $R^{O(\epsilon)}\delta^{D_k/2-O(\epsilon)}$ for $k=n$ or $d$; weak convergence identifies the sum with the limiting chaos transform minus the coarse part. In volume, integrate the coarse integral by parts $J$ times in the direction $\omega=\xi/|\xi|$, as in \cite[(5.3)]{OV}. The interior term is $O(R^{O(\epsilon)}(R\delta)^{-J})$ by the derivative estimates and the mass expectation; choose $J$ large relative to $\eta$. The boundary terms are
\[
 |\xi|^{-1}(|\xi|\delta)^{-\ell}
 \int_S e^{-i\xi\cdot x}A(x,\omega)\delta^\ell
 \partial_\omega^\ell\rho_\delta(x)\dd\sigma(x),\qquad 0\le\ell<J,
\]
up to constant factors, with smooth bounded coefficients. Surface chaos uses the same integral with $A=1,\ell=0$ and no prefactor.

\paragraph{Oscillatory localization.}
Consider a unit-scale chart of mass factor $a^\beta$ and phase $K\phi(z)$ where $\nabla\phi$ is comparable to $G(z)-v$ for a uniformly bi-Lipschitz $G$, with uniformly smooth phase. When $\delta/a\lesssim K^{-1/2}$, its normalized angular $L^q$ contribution is, up to arbitrarily small power losses,
\[
 a^\beta K^{-C_q/2},\qquad C_q=\min(L(q),D_n). \tag{4}
\]
For $K\le R^{4\epsilon}$ use the absolute mass bound (by expectation of the fine factor, Markov and the derivative bounds). Otherwise decompose into the coarse density at $t_0\asymp K^{-1/2}$ and the bands $\delta/a\lesssim t\le t_0$. For each band localize by $|G(z)-v|\lesssim u$, where $u=\min(1,C_0R^\epsilon/(Kt))$ and the saturated cutoff includes the whole chart. Outside the cutoff integrate by parts $N$ times with $\nabla\phi/|\nabla\phi|^2$. Its order-$j$ derivatives cost $u^{-1-j}$; scaled amplitude derivatives cost $t^{-1}$ each, and $u\gtrsim t$. Thus the exterior loss is $O(a^\beta R^{O(\epsilon)}(Kut)^{-N})$. The powers from bounds for derivatives may be taken arbitrarily small after $N$ is fixed. Inside the cutoff use (3), or use Cauchy--Schwarz for the initial coarse density since its cutoff meets $O(R^{n\epsilon})$ cells. A spatial $u$-box meets a set of $v$ of volume $O(u^n)$ and each $v$ meets only $O(1)$ such boxes. Equation (2) therefore supplies
\[
 a^\beta u^{L(q)}(t/u)^{D_n/2}
 \le a^\beta(ut)^{C_q/2}\lesssim a^\beta(R^\epsilon/K)^{C_q/2}.
\]
Sum the logarithmically many scales. If $|\nabla\phi|$ is bounded below, the same argument gives the uniform nonstationary bound $a^\beta K^{-D_n/2}$ up to small power losses: integrate by parts for $Kt\ge R^\epsilon$ and use (2) at $u=1$ for the remaining bands. Here $\delta^\ell$ causes no additional cost since $\delta\lesssim at$.

On ordinarily curved patches set $a=1$ and $K\asymp R$ in (4) near the normal and use the nonstationary bound elsewhere. At a type-$m$ point split into smooth annular patches $|y|\asymp a$ down to $a_0\asymp R^{-1/m}$ and one central ball. On the annuli $a^{-m}f(az)\to P_m(z)$ in every fixed smooth norm, so a bounded number of uniformly controlled subpatches make the gradient bi-Lipschitz. Near the pole normals, $|\omega'|\lesssim a^{m-1}$, take $v=-\omega'/(\omega_da^{m-1})$ and $K\asymp Ra^m$. Then $\delta\lesssim a/\sqrt K$ since $a/\sqrt K\gtrsim R^{-1/2}$. Angular rescaling contributes $a^{(m-1)n/q}$. Thus (4) gives
\[
 a^{\beta+(m-1)n/q}(Ra^m)^{-C_q/2}. \tag{5}
\]
The central ball satisfies (5) by the absolute mass bound. The original angular cutoff radii are bounded below by a constant times $a^{m-1}(Ra^m)^{-1/2}\gtrsim R^{-1}$, justifying the mesh bound. In other directions stratify by $b\asymp|\omega'|\gg a^{m-1}$ and apply the nonstationary bound with $K=Rab$. The contribution is $a^\beta b^{n/q}(Rab)^{-D_n/2}$. At $b\asymp1$ this is at most $R^{-D_n/2}$ and at $b\asymp a^{m-1}$ it is bounded by (5); a power of $b$ is controlled by its endpoints. Taking the endpoints of (5) in $a$ yields $R^{-\min(C_q,T_m(q))/2}$. Summation and then $\eta,\epsilon\downarrow0$ give the asserted lower bounds, using $D_d\le D_n+1$ in volume, which follows from the piecewise formula and its dimension derivative.

\paragraph{Local box test.}
For a positive finite measure $\omega$ and $s<F_q(\omega)$, consider locally supported boxes $B_i$ with lateral radius $r$, normal thickness $h\le r$, and normals $N_i$ separated by $h/r$. The local boundary graphs over slightly enlarged lateral ranges have height $O(h)$; the measure is supported on the graphs or on the corresponding local inner sides. Then
\[
 (h/r)^n\sum_i\omega(B_i)^q\lesssim h^{qs/2}. \tag{6}
\]
For $q=\infty$ this reads $\max_i\omega(B_i)\lesssim h^{s/2}$.
Use a smooth bump dominating the box indicator and take an order-$M$ finite difference translated along the normal towards the empty side. Choose spacing a sufficiently large fixed multiple of $h$, so shifted copies miss the measure. The transform has majorant $Cr^nh W_i(\xi)$, where $P_i$ projects tangentially and
\[
 W_i=(1+r|P_i\xi|)^{-N}(1+h|\xi\cdot N_i|)^{-N}
       \min(1,h|\xi\cdot N_i|)^M.
\]
Its integral without $Cr^nh$ is $O((r^nh)^{-1})$. Packing about both signs of the frequency direction bounds the angular sum of half the tangential weights by $C[1+(h|\xi|)^{-n}]$. The remaining decay controls large $h|\xi|$ to arbitrary order and the finite difference controls small $h|\xi|$; hence $\sum_iW_i\lesssim_A\min((h|\xi|)^A,(h|\xi|)^{-A})$ with $N,M$ large given $A$. Fourier inversion and Jensen bound the left of (6) by $Ch^d\int|\widehat\omega|^q\sum_iW_i\,\dd\xi$. An annular sum proves (6); for $q=\infty$ use the pointwise decay and the one-box integral.

\paragraph{Matching upper bounds.}
On a small ordinarily curved patch take a separated $r$-grid of boxes at height $h=r^2$, containing the graph in the surface case and lying completely inside $D$ in the volume case. Their normals are separated by a constant times $r$. For every $0\le b<\sqrt{2n}$ and fixed $\epsilon>0$, with probability bounded away from zero, at least $r^{-n+b^2/2+O(\epsilon)}$ of these boxes have coarse field $b\log(1/r)+O(\epsilon\log(1/r))$. To prove this, integrate the $b$-tilted normalized coarse density over the patch. Its expectation is fixed positive and its $1+\kappa$ moment is uniformly bounded by \cite[Proposition 2.2]{OV}. Gaussian tilting shows the expectation of the mass outside the field window goes to zero. H\"older then gives positive probability that a fixed positive mass remains, and each selected cell contributes $O(r^{n-b^2/2-O(\epsilon)})$. Derivative estimates transfer the field bounds across each box. A fine grid followed by selection of a separated color gives the same conclusion.

Given the coarse field, each selected box has probability bounded below of fine mass at least a fixed fraction of its reference mass $r^nh^\lambda$, where $\lambda=0$ or $1$ for surface or volume. In horizontal coordinates scaled by $r$ and normal coordinates by $h$, distance is at least the horizontal distance times $r$. Compare the fine covariance to the $n$-dimensional cut-off covariance extended constantly in the normal coordinate, plus a fixed independent Gaussian constant. Kahane and \cite[Proposition 2.2]{OV} bound a normalized $1+\kappa$ moment uniformly when $1+\kappa<2n/\gamma^2$; first moments are the reference masses. This is the argument of \cite[Lemma 5.3]{OV}, uniform here for $h\le r$. H\"older gives the asserted probability. The conditional expected fraction of successes is bounded below, so a fixed positive fraction succeeds with uniformly positive probability, without any independence requirement among boxes.

Each success has full mass at least $h^\lambda r^{\beta-\gamma b+O(\epsilon)}$. Estimate (6), with $h=r^2$, gives
\[
 F_q\le 2\lambda+
 \inf_{0\le b<\sqrt{2n}}\left(\beta-\gamma b+\frac{b^2}{2q}\right)
 =2\lambda+L(q).
\]
For a fixed exponent larger than this infimum choose $b$, then $\epsilon$, so that it is excluded on the limsup of the successes. Uniformly positive dyadic success probabilities give a positive-probability limsup. The event of this fixed upper bound is in the completed tail sigma-field by smooth multiplier invariance under removal of any finite set of initial bands, so has probability one. Use countable approximation of the exponent. At an exceptional point take just one box with $h=r^m$. The point is fixed, so its coarse density supplies $r^{\gamma^2/2+o(1)}$ uniformly. The fine-mass estimate and (6) give $F_q\le2\lambda+T_m(q)$ by the same tail argument. For $q=\infty$ one uses the largest successful box.

The volume bulk upper bound $D_d$ follows from the local correlation dimension in \cite[(2.3)--(2.4)]{OV}. For surface apply the coarse field count and the fine-mass estimate on one chart with reference mass $r^n$. Its correlation integral at scale $Cr$ dominates the sum of squared masses on disjoint cells. The positive-probability limsup and tail argument bound its correlation dimension by $\inf_{0\le b<\sqrt{2n}}[-n+b^2/2+2(\beta-\gamma b)]=D_n$. The identification of the surface correlation and Fourier energy dimensions follows from the Riesz energy formula, since $D_n<d$. Both upper bounds pass to all $q$ by monotonicity. Finally take the common probability-one event for $q=2,\infty$ and a dense countable set. Monotonicity of normalized annular norms and continuity of the claimed formula give the conclusion for all $q$ simultaneously.

\noindent AI tools used: ChatGPT
\end{document}